\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Purely inseparable points in the ordinary Grothendieck ring},pdfauthor={Mark Gladden}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{example}{Example}
\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Lef}{\mathbb L}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\WR}{\mathrm{WR}_p}
\title{Purely inseparable points in the ordinary Grothendieck ring}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Assume weak resolution by projective modifications over
$\overline{\F}_p$. For every field $K$ of characteristic $p$, the
classes of its finite purely inseparable extensions are linearly
independent over the Laurent polynomials in the Lefschetz class in
$K_0(\Var_K)[\Lef^{-1}]$. Products of these point classes are given
by compositum. The proof uses the Hodge realization of Annala,
Satriano, and Sundbo and a separate one-variable specialization for
each containment row. Independently of resolution, the discrepancies
for the substitution $(x,z)\mapsto(x,pz)$ on a fixed Witt plane
over any perfect field of characteristic $p$ generate the localized universal-homeomorphism ideal. Over a prime
field the first nonzero discrepancy occurs at two Witt digits under
the same resolution hypothesis. A relative symmetric-power calculation
gives an integral coefficient test for the universal-homeomorphism
ideal with transfers.
\end{abstract}

\section{Inseparable points and the compositum algebra}
For a Noetherian base $S$, write $R(S)=K_0(\Var_S)$ for the ordinary ring of
separated schemes of finite type over $S$, with the closed/open scissors
relation. Reduction preserves a class. Write $R(K)=R(\Spec K)$ for a
field and $M(S)=R(S)[\Lef_S^{-1}]$, with $\Lef_S=[\A^1_S/S]$.
Base change is multiplicative, and composition of structure maps gives
additive pushforward with the projection formula. Write $I_{\rm uh}(S)$
for the ideal of differences along finite universal homeomorphisms
over $S$.

Nicaise and Sebag ask whether a universal homeomorphism preserves an
ordinary scissors class and single out finite purely inseparable points
\cite[Question 1.2 and the following example]{NS}. Bilu and Howe
isolate the first-root example over $\F_2(t)$
\cite[Remark 2.5.3]{BH}. Annala, Satriano, and Sundbo construct a
Hodge realization and exhibit a Frobenius surface pair it distinguishes
\cite[Theorems A and C, \S5]{ASS}. We use their realization to test
linear relations on an entire set of point classes. Geometric
point counts cannot distinguish these extensions: after reduction
each becomes a single point over an algebraic closure. Instead we
ask which extensions become trivial over each of the fields in a
putative relation. The proof realizes those containment tests on curves.
We then examine the same universal-homeomorphism differences in two
settings where they can be calculated explicitly: finite Witt
coordinates and a relative symmetric-power series.

Fix a prime $p$ and put $k_0=\overline{\F}_p$. We use $(\WR)$
for the hypothesis that every reduced variety over $k_0$ admits a
projective birational morphism from a smooth variety, as in
\cite[Proposition 3.20]{ASS}. For a field $K$ of characteristic $p$,
let $\mathcal P_K$ be the intermediate fields finite over $K$ in a
fixed perfection $K^{\mathrm{perf}}$. No resolution assumption is made
over $K$. Compositum is the join and $K$
is the unit.

\begin{theorem}[Independence of inseparable point classes]\label{thm:points}
Assume $(\WR)$. For every field $K$ of characteristic $p$ the map
\[
 \Z[T,T^{-1}][\mathcal P_K]\longrightarrow M(K),\qquad
 T\longmapsto\Lef_K,\quad A\longmapsto[\Spec A/K]
\]
is an injective ring homomorphism. The polynomial counterpart into
$R(K)$ is also injective. The algebra on the left is the free module
on $\mathcal P_K$ with multiplication given by compositum.
\end{theorem}

The multiplication rule is unconditional. For finite purely
inseparable extensions $A,B/K$, the tensor product has one prime
by radicial base change, and the map to their compositum is
surjective. Its reduction is therefore $AB$. A purely inseparable
field has a unique $K$-embedding into the chosen perfection.

\subsection{A detector over each one-variable function field}
The Hodge ring map of \cite[Theorem A and Example 3.11]{ASS}
starts on the Grothendieck ring of resolvable motives. It is
$(\WR)$ that permits composition with the compactly supported
motive of \emph{every} variety over $k_0$
\cite[Propositions 3.20--3.21]{ASS}. For smooth projective $X$
we use the convention $[x^ay^b]\mathrm{Hod}(X)=
\dim_{k_0}H^b(X,\Omega^a_{X/k_0})$. In particular $\Lef$ maps
to $xy$, as is seen on $\PP^1$ minus a point.
Every class of dimension at most $r$ is an integral combination of
smooth projective classes of dimension at most $r$: treat one integral
piece at a time, take a projective model of its function field, resolve
that model, and subtract lower-dimensional complements of a common
open. Thus both exponents in its Hodge polynomial are at most $r$.
After localization, $[X]\Lef^{-j}$ has both exponents at most
$\dim X-j$. Every fixed coefficient therefore defines a continuous
additive test on the dimension completion
\cite[Propositions 4.10--4.11]{ASS}; no injectivity of the map to the
completion is needed.

\begin{lemma}\label{lem:detector}
Assume $(\WR)$. Let $C$ be a smooth projective integral curve over
$k_0$ with function field $H$. If $P\in\Z[T]$ and
$P(\Lef_H)(1-[\Spec H^{1/p}/H])=0$ in $R(H)$, then $P=0$.
\end{lemma}
\begin{proof}
Use the smooth projective, geometrically connected curve family
$E\to B$ of positive Hodge-bundle degree from
\cite[Lemma 5.1 and Example 5.3]{ASS}; see also
\cite[preprint Corollary 5.5]{Saidi}. Choose separating rational
functions on $C$ and $B$ and form the compositum of their fields
over a common $k_0(t)$ in a separable closure; call this
compositum $H'$. Normalizing $\mathbb{P}^1_{k_0}$ in $H'$ gives
a smooth projective integral curve $D$ with function field $H'$
and finite separable maps to $C$ and $B$.
For any smooth integral curve field $J/k_0$, $\Omega^1_{J/k_0}$ has
dimension one, so a $p$-basis has one element and $[J:J^p]=p$
\cite{StacksPBasis}. As $H'/H$ is separable,
$H^{1/p}$ is linearly disjoint from $H'$ over $H$; their compositum
is contained in $(H')^{1/p}$ and has degree $p$ over $H'$. Hence it
is $(H')^{1/p}$. The difference in the lemma base changes to
$\delta_D=1-[\Spec (H')^{1/p}/H']$. We will not apply the Hodge
realization to this field. Instead we use the relation on the base
curve to obtain an equality between surface classes over $k_0$.

The relative Frobenius $g:D^{(-1)}\to D$ from the inverse Frobenius
twist has generic extension $(H')^{1/p}/H'$. This is a genuine
degree-$p$ residue field at the generic point, not a geometric fiber.
At each closed point the smooth-curve Frobenius has one point of
residue field $k_0$ and scheme-theoretic length $p$ (a local parameter
pulls back to a $p$th power of a parameter). Its scissors class is
$1$, not $p$, since reduction does not change that class.
The relation over $H'$ spreads to a nonempty open of $D$: only
finitely many cuts and isomorphisms witness it. The complement consists
of finitely many closed points, at each of which the difference is zero.
Adding these strata back gives the ordinary relative-ring identity
(the curve case of \cite[Lemma 2.5.5]{BH})
\[
 P(\Lef_D)\big([D^{(-1)}/D]-1\big)=0
\]
in $R(D)$. Multiply by $[E\times_B
D/D]$ and push forward to $k_0$. The projection formula gives
$P(\Lef_{k_0})$ times the difference of the two smooth projective
surface classes arising from the family on $D$ and its pullback
along $g$.

With $n=\deg(D\to B)$ and $\lambda$ the Hodge bundle of $E\to B$,
the two Hodge-bundle degrees are $n\deg\lambda$ and $pn\deg\lambda$.
The bases have the same genus. Their coherent Euler characteristics
therefore differ by $(p-1)n\deg\lambda>0$
\cite[Lemma 5.1 and Proposition 5.2]{ASS}. The Hodge polynomial
difference is nonzero: evaluation at $x=0$, $y=-1$ recovers
$\chi(\mathcal O)$ on smooth projective varieties. For a nonzero
$P$, the polynomial $P(xy)$ is nonzero in the domain $\Z[x,y]$,
contrary to the pushed-forward relation.
\end{proof}

\subsection{The containment rows}
\begin{proof}[Proof of Theorem~\ref{thm:points}]
First let $K/\F_p$ be finitely generated of positive transcendence
degree. For a putative relation with coefficients $Q_i(T)$, choose
$c\geq0$ so that $T^cQ_i(T)\in\Z[T]$ for every $i$. Their evaluated
sum has zero image in $M(K)$, so some further power $\Lef_K^n$
annihilates it in $R(K)$. Set $P_i(T)=T^{c+n}Q_i(T)$. This uses
the definition of localization, not cancellation of $\Lef_K$. For
distinct $A_i$ we now have
\begin{equation}\label{eq:relation}
 \sum_i P_i(\Lef_K)[\Spec A_i/K]=0\qquad\text{in }R(K).
\end{equation}
Fix a row $W=A_j$ and base change to $W$. The reduced fields are
$WA_i$, trivial exactly when $A_i\subseteq W$. In each nontrivial
field choose $\beta_i\notin W$ with $\beta_i^p=b_i\in W$ by taking
the last nontrivial $p$-power of an element outside $W$. The
extension $Wk_0/W$ in a common algebraic closure is separable,
so $b_i$ remains outside $(Wk_0)^p$.

Write $J=Wk_0$. Choose a smooth affine integral $k_0$-variety
$U=\Spec R$ with function field $J$, possible since $k_0$ is perfect. For each field $WA_i k_0$, take finitely many field
generators $\gamma$, including the selected $\beta_i$ if there is
one. After inverting finitely many nonzero elements of $R$, a common
$p^h$th power of each generator belongs to $R$, and so do the $b_i$.
Take the subalgebra $R_i$ generated by these elements over $R$
\emph{inside that field}, with
$R_i=R$ for a trivial extension. It is finite integral and
$R_i^{p^h}\subset R$, so $\Spec R_i\to U$ is surjective and radicial.
The selected relation $\beta_i^p=b_i$ holds in $R_i$ itself.
The ordinary scissors equality \eqref{eq:relation} with these models
holds after one more shrinking: the finitely many schemes, cuts and
isomorphisms witnessing the generic equality all spread on a common
principal open (the spreading argument of
\cite[Proposition 2.9]{Nicaise}).

Since $k_0$ is perfect, the kernel of $d:J\to\Omega^1_{J/k_0}$
is $J^p$ by the $p$-basis criterion \cite{StacksPBasis}. Thus every
selected $db_i$ is nonzero at the generic point. Choose a closed
point $u$ where all remain nonzero; $k_0$ is infinite, so some
tangent vector at $u$ avoids their finitely many kernels. If there are no such constraints
choose any nonzero tangent vector. In an \'etale coordinate chart
pull back the line through the image of $u$ with that direction.
Restrict its component through $u$ to a smooth integral curve.
The differential of the chart identifies its tangent space at $u$
with that of affine space; the pulled-back line has the chosen tangent.
Thus each restricted $db_i$ is nonzero at $u$, hence at the generic
point of this one curve. Let $H=k_0(C)$ be its function field, with
$C$ the smooth projective model. Each trivial cover stays the identity.
Each other specialized algebra $R_i\otimes_R H$ is finite, nonzero
and radicial, so its reduction is one field. In this field the image of
$\beta_i$ has $p$th power $b_i|_H$, which is not in $H^p$ because its
differential is nonzero. The reduced fiber field is therefore nontrivial, regardless of any
nilpotents in the specialized algebra. We do not need to preserve
degrees or distinguish two nontrivial fibers from one another: a row
only records whether $A_i\subseteq W$.

Every nontrivial finite purely inseparable extension of $H$
contains $H^{1/p}$, since it contains a degree-$p$ subextension
inside $H^{1/p}$ and $[H^{1/p}:H]=p$. Consequently
multiplication by $\delta_C=1-[\Spec H^{1/p}/H]$ kills the class
of each nontrivial fiber field by the compositum rule, and sends
the class of the trivial field to $\delta_C$. Applying this to the spread relation on
the generic curve fiber yields
\[
 \left(\sum_{A_i\subseteq W}P_i(\Lef_H)\right)\delta_C=0.
\]
Lemma~\ref{lem:detector} forces the containment sum to vanish
as a polynomial. Take rows $W=A_j$ and order the finite list
by a linear extension of inclusion. The resulting system is
unitriangular, so all $P_i$ vanish. Since the factor $T^{c+n}$ is
a unit in $\Z[T,T^{-1}]$, all original coefficients vanish.

If $K=\F_q$, it has no nontrivial purely inseparable extensions.
After clearing denominators and witnessing zero in the ordinary ring,
point counts over $\F_{q^r}$ give $P(q^r)=0$ for every $r\ge1$.
These are infinitely many distinct integers, so $P=0$.

For arbitrary $K$, put sufficiently high $p$-powers of chosen generators
$\alpha_{ij}$ of all the $A_i$ into a single finitely generated
subfield $K_0\subseteq K$. Take $A_{i,0}=K_0(\alpha_{ij}:j)$ in
the common overfield. Reduction of $K\otimes_{K_0}A_{i,0}$ gives
$A_i$, hence gives its class. As before, clear the Laurent denominators and multiply
by a further power of $\Lef_K$ witnessing zero in the ordinary ring.
Only finitely many schemes, cuts and isomorphisms witness that equality;
it therefore descends after enlarging $K_0$ to a finitely generated
$K_1\subseteq K$. At that stage reduce the tensors again: their
classes are the fields $K_1A_{i,0}$. They remain distinct, since a
coincidence would persist upon taking compositum with $K$. Apply
the finitely generated case over $K_1$, using the finite-field
argument if $K_1$ is finite. Finally a polynomial relation
in $R(K)$ would give a Laurent relation in $M(K)$, so the polynomial
assertion follows as well.
\end{proof}

\begin{example}[Tower and branching]
For $F=\F_p(t)$ and $F_n=F(t^{1/p^n})$, the classes
$e_n=[\Spec F_n/F]$ satisfy $e_ie_j=e_{\max(i,j)}$. Thus
$d_n=e_n-e_{n+1}$ are pairwise orthogonal idempotents, nonzero
under $(\WR)$. For a finite purely inseparable field extension
$A/K$, additive forgetting $j$ and restriction $\rho$ satisfy
$\rho j=\mathrm{id}$ and $j\rho=[\Spec A/K]\cdot(-)$ by the
nilpotent diagonal and the product formula. Hence
$\ker\rho=(1-[\Spec A/K])R(K)$. In the tower,
$1-e_n=\sum_{i=0}^{n-1}d_i$. Each restriction is surjective since
$\rho j=\mathrm{id}$; continuity identifies
$R(F^{\mathrm{perf}})$ with $\varinjlim_n R(F_n)$
\cite[Proposition 2.9, spreading argument]{Nicaise}. The union of
the finite-stage kernels therefore gives
the unconditional exact sequence
\[
 0\longrightarrow\bigoplus_{n\ge0}d_nR(F)
 \longrightarrow R(F)\longrightarrow R(F^{\mathrm{perf}})
 \longrightarrow0 .
\]
Under $(\WR)$ every summand is nonzero. The kernel is then not finitely generated as an ideal:
any finite list in it has support in only finitely many summands,
and multiplication preserves that support.

For $K=\F_p(s,t)$ the $p+1$ degree-$p$ fields generated by
$(s^at^b)^{1/p}$ for $[a:b]\in\PP^1(\F_p)$ give a finite branching
example. Two distinct lines generate $G=K(s^{1/p},t^{1/p})$
by invertibility of their exponent matrix modulo $p$. The chosen lines
need not exhaust the degree-$p$ subfields of $G/K$. Thus
$e_G$, the $e_\ell-e_G$, and $1-\sum_\ell e_\ell+pe_G$
are pairwise orthogonal idempotents. Theorem~\ref{thm:points}
gives their nonvanishing.
\end{example}

\section{Universal-homeomorphism differences in one Witt plane}
\begin{lemma}[Elementary covers]\label{lem:elementary}
Let $S$ be separated and of finite type over a field of characteristic $p$.
Finite universal-homeomorphism differences in $R(S)$ are generated additively
by pushforwards of differences for $A[w]/(w^p-a)$ over affine
intermediate bases $\Spec A\to S$.
\end{lemma}
\begin{proof}
Begin with disjoint integral affine opens of the target at its
generic points. The reduced source over each open is integral
with a finite purely inseparable function-field extension.
Represent a tower of degree-$p$ steps by adjoining roots
successively after shrinking downstairs. A denominator in a
finite intermediate affine model can be made invertible by
removing the image of its zero locus, which avoids the generic
point. The top model and the actual reduced source agree after
another shrinking that spreads the generic isomorphism and its
inverse. A birational step is an isomorphism on an open.
Telescope the differences and use Noetherian induction on
the closed remainders. Base change of a finite universal
homeomorphism preserves that property, so multiplication by
another class introduces no additional kind of generator.
\end{proof}

\begin{theorem}[One fixed plane]\label{thm:plane}
Let $k$ be perfect of characteristic $p$. On the $p$-adic completion of the
affine plane over $W(k)$ consider $h(x,z)=(x,pz)$. For a
geometric finite-level cylinder $B$, put
$\Delta(B)=\mu(hB)-\Lef_k^{-1}\mu(B)$. The ideal generated
by these discrepancies in $M(k)$ equals $I_{\rm uh}(k)M(k)$.
\end{theorem}
\begin{proof}
A length-$N$ cylinder is specified by a constructible set
$D\subseteq\A_k^{2N}$ on the first $N$ Witt coordinates of
each variable, with measure $[D]\Lef_k^{-2N}$. We take the image on
geometric arcs and use the reduced constructible class of its truncation. Multiplication
by $p$ on Witt vectors in characteristic $p$ is $VF$:
$(z_i)_i\mapsto(0,z_0^p,z_1^p,\ldots)$ \cite{Kedlaya}. The
determinant is $p$, of order one. On algebraically closed
extensions Frobenius is bijective. At output length $N+1$ the
first $z$ digit is zero, the extra $x$ digit is free, and the
other digits range over $q_N(D)$, where $q_N(u,v)=(u,v^p)$
componentwise on $v$. All later digits are unrestricted. Hence
\begin{equation}\label{eq:delta}
 \Delta(B)=\Lef_k^{-2N-1}\big([q_N(D)]-[D]\big).
\end{equation}
Reduced locally closed strata of $D$ and their images are
related by finite universal homeomorphisms. This proves one
containment. Adding free input digits preserves the formula.

For the reverse containment, embed an affine base $Y=\Spec A$
in $\A^m_k$. Put its coordinates in the first $m$ digits of
$x$ and put the root coordinate $w$ of the cover $w^p=a$ in
the first digit of $z$. At length $N\ge\max(m,2)$ leave every
other digit free. For the root cover $D_0$ the source class
is $[D_0]\Lef_k^{2N-m-1}$. The image is defined at the same
length and has class $[Y]\Lef_k^{2N-m-2}$ because the
transformed root coordinate is the graph of $a$ and the last
input $z$ digit is unconstrained. The
discrepancy is $\Lef_k^{-m-2}([Y]-[D_0])$. Apply
Lemma~\ref{lem:elementary}. The digit length supplies the
spectator coordinates while the formal plane stays fixed.
\end{proof}

A ring homomorphism from $M(k)$ satisfies the specified
Jacobian rule on all geometric finite-level cylinders exactly
when it factors through the modified quotient. Nicaise and Sebag
prove the identity in that quotient in a more general setting
\cite[\S5.1, corrected Lemma 5.2]{NS}. Point images over an
imperfect extension can differ because a digit may have no $p$th
root. Over $\F_p$ the one-variable map $z\mapsto pz$ alone gives
zero discrepancy at every level, since raising the whole tuple to the
$p$th power preserves every $\F_p$-constructible condition.

\begin{theorem}[Sharp depth over the prime field]\label{thm:depth}
For each prime $p$, all one-digit inputs for
Theorem~\ref{thm:plane} over $\F_p$ have zero discrepancy.
Assuming $(\WR)$ for this $p$, there is a two-digit input with
nonzero discrepancy in
$M(\F_p)$ and in its dimension completion.
\end{theorem}
\begin{proof}
At length one, $q_1(u,v)=(u,v^p)$ is a finite universal
homeomorphism of the plane. It preserves the class of the whole
plane. Since it is a homeomorphism on underlying spaces, images
commute with complements and disjoint unions. A locally closed
integral piece of dimension two is open in the plane, so it
suffices to treat curves and points. At a closed point the induced
extension of finite residue fields is purely inseparable, hence trivial.

For a curve stratum $D$ put $D'=q_1(D)_{\mathrm{red}}$.
Shrink $D'$ to a dense open $V$ on which both $V$ and its
inverse image $U\subset D$ are smooth: remove the singular
points of $D'$ and the images of those of $D$. The finite
complements correspond pointwise with isomorphic residue fields.
The map $U\to V$ extends to a map $f:C\to C'$ of smooth proper
models. Moreover $U=f^{-1}(V)$: $U$ is finite and normal over
$V$, and hence is its normalization in $\F_p(C)$. The purely
inseparable map $f$ is an iterate of relative Frobenius followed
by an isomorphism \cite{StacksCurves}. Over $\F_p$ that Frobenius
is absolute, the identity on the underlying space of $C$. Thus
the isomorphism $C\simeq C'$ restricts to an isomorphism
$U\simeq V$ (the map $U\to V$ itself need not be an isomorphism).
Adding back the finite complements proves $[D]=[D']$.

At length two impose $z_0^p=f(x_0,x_1)$ and leave $z_1$ free.
For $H_f=\{w^p=f(u,v)\}$ the length-two input class is $[H_f]\Lef$.
The length-two output truncation in $\A^4$ has class $\Lef^2$:
its first $z$ digit is zero and its second is determined by $f$.
At output length three the extra $x$ digit and the third $z$ digit
are free. Equivalently, $[q_2(D)]=\Lef^3$ in
\eqref{eq:delta}, which gives the same discrepancy:
\begin{equation}\label{eq:surface}
 \Delta(B)=\Lef^{-4}(\Lef^2-[H_f]).
\end{equation}
For $p=2$ take $f(u,v)=uv(u^3+v^3+1)$. This is a chart of the
classical inseparable double plane of Dolgachev and Kond\=o
\cite[Theorem 1.1 and \S4.2, equation (4.1)]{DK}. Its smooth
projective K3 model over $k_0$ has $h^0(\Omega^2)=1$.

For odd $p$ take $f(u,v)=u^{p+1}+v^{p+1}+uv$. Lang explicitly
identifies $w^p=f(u,v)$ as a surface studied in Chapter~7 of his
dissertation and credits Zariski with an isomorphic model
\cite[abstract, description of Chapter~7]{Lang}. The equation is
classical; we use it as a two-digit test. Its projective closure satisfies
\[
 W^pT=U^{p+1}+V^{p+1}+UVT^{p-1}.
\]
The affine radicand has nonzero differential generically, giving
integrality. The hyperplane at infinity is not a component.
At infinity the $U,V$ partials force $U=V=0$ at a possible
singularity, where the $T$ derivative is nonzero. In the affine
chart the critical equations give $v=-u^p$, $u^{p^2}=u$, with
one $w$ over each pair. The hypersurface is normal by the
hypersurface depth condition and regularity in codimension one.

At each singular point the translated radicand starts with $uv$.
Write a homogeneous error of degree $r\ge3$ as
$uA_{r-1}+vB_{r-1}$ and remove it modulo higher degree with
$(u,v)\mapsto(u-B_{r-1},v-A_{r-1})$. Iteration in the completion
gives $ab=w^p$. Blowing up the point in $ab=w^n$ gives smooth
$a,b$ charts and $a'b'=w^{n-2}$ in the $w$ chart. These
completed chart computations test regularity of the algebraic
blowups. Adjunction cancels the ambient discrepancy $2$ with
the hypersurface multiplicity $2$ at each step. For the resulting
resolution $\pi:X_p\to\overline H_f$, normality gives
$\pi_*\mathcal O_{X_p}=\mathcal O_{\overline H_f}$; crepancy
therefore identifies the canonical sections on the two models.
Hypersurface adjunction and the restriction sequence give
\[
 h^0(X_p,\omega_{X_p})=
 h^0(\PP^3,\mathcal O_{\PP^3}(p-3))=\binom p3.
\]
The universal homeomorphism here is the affine projection.

For each surface choice the model and $H_f$ have a common
dense open with complements of dimension at most one. The
$x^2y^0$ coefficient of the numerator of \eqref{eq:surface}
under the Hodge realization is therefore $-1$ for $p=2$ and
$-\binom p3$ for odd $p$. After shifting by $\Lef^{-4}$
the detector is the coefficient at $x^{-2}y^{-4}$. Since
base change to $k_0$ preserves the filtration by virtual
dimension, this also detects the discrepancy in the
completion over $\F_p$.
\end{proof}

Point counting over every finite extension gives zero for
\eqref{eq:surface}, since the affine projection is bijective
on those points. These examples leave generation at depth two
undetermined.

\section{An integral test using relative symmetric powers}
\begin{theorem}[A finite coefficient test]\label{thm:witt}
Over $S=\Spec\F_p[a]$, let $U=\Spec\F_p[z]\to S$ be given by
$a\mapsto z^p$. Put $e=[U/S]$ and $d=1-e$. Take the
scheme-theoretic symmetric quotient before reduction and let
$Z(t)=\sum_{m\ge0}[\operatorname{Sym}^m_S U/S]t^m$.
For big-Witt multiplication $\star$, with ordinary series division,
\begin{equation}\label{eq:witt}
 \frac{Z(t)}{Z(t)\star Z(t)}-1=d\big((1-t^p)^{p-1}-1\big).
\end{equation}
Its coefficients through degree $p(p-1)$ generate the principal
ideal $(d)$ in $R(S)$, without inverting $\Lef_S$.
The least family of ideals containing these coefficients and
closed under pullback and separated finite-type additive
pushforward is $I_{\rm uh}$ on separated finite-type $\F_p$-bases.
\end{theorem}
\begin{proof}
Write $A=\F_p[a]$ and $B=A[z]/(z^p-a)$. For $m\ge1$,
multiplication $B^{\otimes_A m}\to B$ has nilpotent kernel
generated by differences of the $z$ coordinates. Because $B$
is reduced, the reduced symmetric quotient algebra is the
image of the invariant algebra in $B$. The invariant algebra
has an $A$-basis of orbit sums on tensor words in
$1,z,\ldots,z^{p-1}$. A word orbit with multiplicities $n_j$
maps to the multinomial coefficient times $z^{\sum_j jn_j}$.
If $p\mid m$, the identity
$(\sum_j X_j)^m=(\sum_j X_j^p)^{m/p}$ modulo $p$ shows that a
nonzero multinomial requires $p\mid n_j$ for every $j$.
Then $z^{\sum_j jn_j}\in A$ since $z^p=a$. All of $A$ is already present as scalars. For $p\nmid m$ the
orbit sum with one occurrence of $z$ maps to $mz$, giving all
of $B$. Including degree zero, this gives
\[
 Z(t)=\frac{e}{1-t}+\frac{d}{1-t^p}.
\]
It matters that the invariants were taken before reduction: reducing
the tensor algebra first would leave $B$ with trivial permutation
action in every positive degree. Separately, the reduced relative
self-product $(U\times_S U)_{\rm red}$ is $U$, so $e^2=e$.
The numerator is the series of this reduced representative, not
the symmetric-power series of the nonreduced tensor square. No
multiplicativity of symmetric-power series for general classes is assumed. In the
complementary factors $eR(S)$ and $dR(S)$, the two series are the
Witt unit and $(1-t^p)^{-1}$, respectively. In the second
factor the Witt square is $(1-t^p)^{-p}$. This follows by
ghost coordinates over $\Z$ and then functoriality
\cite[\S1]{Ramachandran}. Equation \eqref{eq:witt} follows.
The coefficient of $t^{p(p-1)}$ is $(-1)^{p-1}d$.

The universal root cover pulls back to each elementary
degree-$p$ root equation over an affine stratum. Closure
under the stated transfers gives all universal-homeomorphism
differences by Lemma~\ref{lem:elementary}. Conversely, pulling back a finite universal homeomorphism preserves
that property, and pushing its difference forward merely composes the
two structure maps. Thus $I_{\rm uh}$ itself is closed under both operations.
\end{proof}

The symmetric-diagonal phenomenon behind the class calculation
is classical. Rydh's divided-power model agrees with the symmetric
quotient in this flat case \cite[\S\S1.2.13 and 1.3.2]{RydhI}. His
rational-point criterion gives the corresponding generic
first-root divisibility test \cite[Proposition 9.6]{RydhII}.
Bilu and Howe describe related obstructions from
radicial points through a motivic inclusion--exclusion identity
\cite[Remarks 7.2.3, 7.3.2, 7.4.3]{BH}. Our calculation gives
an explicit integral obstruction for this particular Witt self-product;
it does not assert that the ordinary relative ring is exponentiable.
The direct pushforward of $d$ to $\F_p$ vanishes since the two
absolute varieties are affine lines.

\paragraph{Scope and contributions.}
Theorems~\ref{thm:points} and \ref{thm:depth}, the latter for
nonvanishing, use $(\WR)$ over $k_0$. The surface calculations
alone give no realization on the whole ordinary ring.
Theorem~\ref{thm:plane}, the one-digit bound and
Theorem~\ref{thm:witt} are unconditional. Verification in this
paper is by the written proofs. Mark Gladden directed the
research and is responsible for the manuscript. AI tools
contributed to derivation, criticism, literature review, and
manuscript preparation.

\renewcommand{\bibfont}{\footnotesize}
\setlength{\bibsep}{1.5pt}
\bibliographystyle{plainnat}
\bibliography{references}

\begin{thebibliography}{13}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Annala et~al.(2026)Annala, Satriano, and Sundbo]{ASS}
Toni Annala, Matthew Satriano, and Evan Sundbo.
\newblock Grothendieck ring of varieties and at-the-characteristic numerical
  invariants.
\newblock arXiv:2610.02690v2, 2026.
\newblock URL \url{https://arxiv.org/html/2610.02690v2}.

\bibitem[Bilu and Howe(2019)]{BH}
Margaret Bilu and Sean Howe.
\newblock Motivic {Euler} products in motivic statistics.
\newblock arXiv:1910.05207v1, 2019.
\newblock URL \url{https://arxiv.org/abs/1910.05207v1}.

\bibitem[Dolgachev and Kond{\=o}(2002)]{DK}
Igor Dolgachev and Shigeyuki Kond{\=o}.
\newblock A supersingular {K3} surface in characteristic 2 and the {Leech}
  lattice.
\newblock arXiv:math/0112283v2, 2002.
\newblock URL \url{https://arxiv.org/abs/math/0112283v2}.

\bibitem[Kedlaya(n.d.)]{Kedlaya}
Kiran~S. Kedlaya.
\newblock Notes on prismatic cohomology.
\newblock Online notes, section on Witt vectors, n.d.
\newblock URL \url{https://kskedlaya.org/prismatic/sec_Witt.html}.

\bibitem[Lang(1981)]{Lang}
Jeffrey~John Lang.
\newblock \emph{The Divisor Classes of the Surface {$z^{p^n}=G(x,y)$} over
  Fields of Characteristic {$p>0$}}.
\newblock PhD thesis, Purdue University, 1981.
\newblock URL \url{https://docs.lib.purdue.edu/dissertations/AAI8210216/}.

\bibitem[Nicaise(2008)]{Nicaise}
Johannes Nicaise.
\newblock A trace formula for varieties over a discretely valued field.
\newblock arXiv:0805.1323v2, 2008.
\newblock URL \url{https://arxiv.org/abs/0805.1323v2}.

\bibitem[Nicaise and Sebag(2009)]{NS}
Johannes Nicaise and Julien Sebag.
\newblock A note on motivic integration in mixed characteristic.
\newblock arXiv:0912.4887v1, 2009.
\newblock URL \url{https://arxiv.org/abs/0912.4887v1}.

\bibitem[Ramachandran(2014)]{Ramachandran}
Niranjan Ramachandran.
\newblock Zeta functions, {Grothendieck} groups, and the {Witt} ring.
\newblock arXiv:1407.1813v2, 2014.
\newblock URL \url{https://arxiv.org/abs/1407.1813v2}.

\bibitem[Rydh(2008)]{RydhI}
David Rydh.
\newblock Families of zero cycles and divided powers: {I}. {Representability}.
\newblock arXiv:0803.0618v1, 2008.
\newblock URL \url{https://arxiv.org/abs/0803.0618v1}.

\bibitem[Rydh(n.d.)]{RydhII}
David Rydh.
\newblock Families of zero-cycles and divided powers: {II}. {The} universal
  family.
\newblock Author's thesis paper, n.d.
\newblock URL \url{https://davidrydh.se/thesis/thesis-paperII.pdf}.

\bibitem[Sa{\"i}di(2003)]{Saidi}
Mohamed Sa{\"i}di.
\newblock On complete families of curves with a given fundamental group in
  positive characteristic.
\newblock arXiv:math/0305120v1, 2003.
\newblock URL \url{https://arxiv.org/abs/math/0305120v1}.

\bibitem[{The Stacks Project Authors}(undated{\natexlab{a}})]{StacksCurves}
{The Stacks Project Authors}.
\newblock The {Stacks Project}, section 53.13, inseparable maps.
\newblock Tag 0CCV, Lemmas 53.13.2--53.13.4, undated{\natexlab{a}}.
\newblock URL \url{https://stacks.math.columbia.edu/tag/0CCV}.

\bibitem[{The Stacks Project Authors}(undated{\natexlab{b}})]{StacksPBasis}
{The Stacks Project Authors}.
\newblock The {Stacks Project}, field extensions, revisited.
\newblock Lemma on $p$-independence and differentials, Tag 07P2,
  undated{\natexlab{b}}.
\newblock URL \url{https://stacks.math.columbia.edu/tag/07P2}.

\end{thebibliography}
\end{document}